\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\title{Odd composite partners at powers of two}
\author{Aafi Khan Malek\\\small Independent researcher}
\date{5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ali Sada asked whether every odd composite integer belongs to a pair of distinct
odd composites whose sum is a power of two. We give an affirmative answer.
For any finite set of positive odd integers, one arithmetic progression of
exponents supplies a larger odd composite partner for each member at once.
We determine the least common exponent for every integer cutoff from 64
through 294 and prove upper and lower bounds for every cutoff at least 9.
Lean 4 checks the bounds and all nine intervals on which the minimum is constant.
\end{abstract}

\section{A common progression}
The occurrence question appears in the comments to OEIS A401106 \cite{sada}.
For example, $9+119=2^7$, with $119=7\cdot17$. The factor 7 can be
predicted from $2^4-9=7$. Since $2^3\equiv1\pmod7$, every exponent
$4+3t$, $t\ge1$, gives another composite partner for 9.

\begin{theorem}\label{thm:main}
Let $k\ge1$, and let $c$ be a positive odd integer with $c+1<2^k$.
Set $m=2^k-c$. If $T$ is a positive multiple of $\varphi(m)$, then
for each $j\ge1$ the integer $d=2^{k+Tj}-c$ is an odd composite larger
than $c$, divisible by $m$.
\end{theorem}
\begin{proof}
The seed difference $m$ is odd and exceeds 1. Euler's theorem gives
$2^{Tj}\equiv1\pmod m$. Multiplication by $2^k$ yields
$2^{k+Tj}\equiv 2^k\equiv c\pmod m$, so $m\mid d$.
Since $2^{k+Tj}\ge 2\cdot2^k$, we have $d\ge 2^k+m>m$ and
$d>c$. The difference of the even power and odd $c$ is odd.
\end{proof}

\begin{corollary}\label{cor:finite}
Given a finite set $S$ of positive odd integers, infinitely many powers of
two have a larger odd composite complement for every $c\in S$.
In particular, every odd composite has a distinct odd composite partner.
\end{corollary}
\begin{proof}
Choose $k\ge1$ with $c+1<2^k$ for every $c\in S$.
Each $\varphi(2^k-c)$ is a positive integer at most $2^k$ and therefore
divides $T=(2^k)!$. Theorem~\ref{thm:main} applies to the same exponents
$k+Tj$ for every $c\in S$. These exponents strictly increase with $j$.
\end{proof}

\newpage
\section{The first common power for the odd composites up to 64}
Call an exponent $e\ge0$ admissible if each odd composite $c\le64$ admits
a distinct odd composite $d$ with $c+d=2^e$. This finite question measures
how early simultaneous partners actually occur.

\begin{theorem}\label{thm:finite}
The smallest admissible exponent is $31$.
\end{theorem}
\begin{proof}
For existence, the table gives a proper divisor $p$ of $2^{31}-c$ for each
eligible $c$. All these complements are odd and larger than $c$.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$c$ &9&15&21&25&27&33&35\\
$p$ &7&5843&47&79&14741&5&3\\
\midrule
$c$ &39&45&49&51&55&57&63\\
$p$ &41&1187&1657&7&59&11&5\\
\bottomrule
\end{tabular}
\end{center}
For $0\le e\le6$, the complement of 63 is at most 1. For $7\le e\le30$,
take $c$ from the following rows. In each column $2^e-c$ is prime.
\begin{center}\small
\begin{tabular}{r*{8}{r}}
\toprule
$e$&7&8&9&10&11&12&13&14\\
$c$&15&15&9&15&9&39&21&15\\
\midrule
$e$&15&16&17&18&19&20&21&22\\
$c$&49&15&9&33&27&27&9&27\\
\midrule
$e$&23&24&25&26&27&28&29&30\\
$c$&15&33&39&27&39&57&33&35\\
\bottomrule
\end{tabular}
\end{center}
Primality in these 24 cases can be checked by trial division up to
$\lfloor\sqrt{2^e-c}\rfloor$. The accompanying script reproduces the
tables by this test. Lean uses Lucas primality certificates for the larger
witnesses and checks the admissibility predicate
directly for $e=31$ and its failure for all smaller natural exponents.
\end{proof}

\newpage
\section{How the minimum changes with the cutoff}
Let $E(B)$ be the least nonnegative exponent $e$ for which every odd composite
$c\le B$ has a distinct odd composite partner summing with it to $2^e$.
The minimum exists by Corollary~\ref{cor:finite}. It is nondecreasing
because every exponent that works at $B$ also works at smaller cutoffs.

\begin{theorem}
The following table gives $E(B)$ for every integer $64\le B\le294$.
Moreover $E(295)>85$.
\end{theorem}
\begin{center}
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
\multicolumn{2}{c}{$B$ range}&$E$&\multicolumn{2}{c}{$B$ range}&$E$&
\multicolumn{2}{c}{$B$ range}&$E$\\
\midrule
64&68&31&91&116&44&143&230&71\\
69&76&34&117&128&51&231&248&79\\
77&90&39&129&142&52&249&294&85\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
For each interval $[a,b]$ with proposed value $e$, the certificate gives a
proper divisor of $2^e-c$ for every eligible $c\le b$. At its lower endpoint
$a$, each exponent from the preceding minimum through $e-1$ has a witness
$c\le a$ for which $2^n-c$ is prime. The earlier minimum excludes all smaller
exponents. Monotonicity now gives equality throughout the interval.
At the last transition, $2^{85}-295$ is prime. Lean checks the divisor tables,
the Lucas primality certificates, and the induction over the intervals.
\end{proof}

\section{Bounds for arbitrary cutoffs}
\begin{theorem}
Let $B\ge9$, $H=\lfloor(B-3)/2\rfloor$, and
$L=\operatorname{lcm}(1,\ldots,H)$. Then
\[
 \lceil\log_2(B+4)\rceil \ \le\ E(B)\ \le\ 1+2L .
\]
\end{theorem}
\begin{proof}
Some $c$ in $[B-5,B]$ is an odd multiple of 3 at least 9:
take $c=9+6\lfloor(B-9)/6\rfloor$. Its odd composite partner is at least 9.
Thus any admissible power is at least $B+4$.

For the upper bound fix an eligible $c$ and put $m=c-2$. This is odd and
at least 7. Its totient is even and at most $m-1\le B-3$, hence
$\varphi(m)/2$ divides $L$. Euler's theorem gives
$2^{1+2L}\equiv 2\equiv c\pmod m$. Put $e=1+2L$.
Since $L\ge H$, we have $e\ge B-3$, and
$2^e=4\cdot2^{e-2}\ge4(e-1)\ge4(B-4)>2B$.
Thus $2^e-c$ is odd, larger than $c$, and has proper divisor $m$.
\end{proof}

\paragraph{Scope and verification.}
The modular periodicity used here is classical and also appears in work
on the density of composite shifted exponentials \cite[Sec.~1.2]{jt}.
The present note answers Sada's occurrence question. The interval table
gives exact minima on the stated range. The upper bound gives a construction
beyond it; the asymptotic growth rate of $E(B)$ is undetermined here.
Priority remains open.
OpenAI Codex assisted with the literature search, proof construction,
formalization, numerical checks and drafting.


\begin{thebibliography}{9}
\bibitem{sada} A.~Sada, \emph{OEIS A401106}, 2026.
\url{https://oeis.org/A401106}.
\bibitem{jt} O.~J\"arviniemi and J.~Ter\"av\"ainen,
\emph{Composite values of shifted exponentials}, Adv. Math. (2023).
\href{https://doi.org/10.1016/j.aim.2023.109187}{doi:10.1016/j.aim.2023.109187}.
\end{thebibliography}
\end{document}